\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor,tikz}
\usepackage{hyperref}
\definecolor{darkblue}{rgb}{0,0,.7}
\definecolor{darkred}{rgb}{.68,0,0}
\definecolor{darkgreen}{rgb}{0,.28,0}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,
 urlcolor=darkblue,pdfauthor={Igor Pak},pdftitle={Undecidability in permutation pattern avoidance}}
\newcommand{\defn}[1]{\emph{\color{darkblue}#1}}
\newcommand{\defna}[1]{\emph{\color{darkred}#1}}
\def\.{\hskip.06cm\relax}
\def\ts{\hskip.03cm\relax}
\def\cF{\mathcal F}
\def\cG{\mathcal G}
\def\cH{\mathcal H}
\def\cA{\mathcal A}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\numberwithin{equation}{section}
\newcommand{\cL}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\newcommand{\Av}{\operatorname{Av}}
\newcommand{\Seq}{\operatorname{Seq}}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cC}{\mathcal C}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}

\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cJ}{\mathcal J}

\newtheorem{cor}[thm]{Corollary}
\definecolor{magenta}{rgb}{.36,0,.36}
\newcommand{\defng}[1]{\emph{\color{darkgreen}#1}}
\newcommand{\defnm}[1]{\emph{\color{magenta}#1}}
\newcommand{\FF}{\mathbb F}
\newcommand{\sg}{\operatorname{sgn}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\Sig}{\Sigma^0_2}
\newcommand{\Pii}{\Pi^0_2}
\newcommand{\PiI}{\Pi^0_1}
\title{Undecidability in permutation pattern avoidance}
\author{Igor Pak}
\address{Department of Mathematics, UCLA, Los Angeles, CA 90095}
\email{pak@math.ucla.edu}
\date{}
\begin{document}

\begin{abstract}
We prove that Wilf-equivalence of finite sets of permutations is
undecidable, even when the sets differ only by interchanging the first
two entries of one pattern.  Wilf-equivalence is also undecidable when
both generating functions are promised to be rational.  We prove undecidability of eventual
equality, eventual dominance, infinitely many reversals and divisibility
of the avoidance numbers by a fixed integer.  For a single class,
rationality, algebraicity, D-finiteness and differential algebraicity
of the generating function are each $\Sigma^0_2$-complete.  The same
construction gives a series which is either rational or differentially
transcendental.  All forbidden patterns can have the same length.
\end{abstract}
\maketitle
\vskip-1.5cm

\section{Introduction}\label{intro}

\subsection{Foreword}
How many terms of two enumeration sequences should we compute
before trying to prove them equal?  Suppose we are given two sets of
patterns of length~$k$ and count the permutations avoiding each set.  There are
only finitely many such sets.  Thus some number of terms suffices
to decide equality.  Can we compute this number from~$k$?

This is precisely the decidability question for
\defna{Wilf-equivalence}.  Given a bound, compare the two sequences
up to that bound.  Conversely, given a decision algorithm, discard
all equivalent pairs and find the first discrepancy for each remaining
pair.  Take the largest of these indices.

We show that \defnm{no such algorithm exists}.  In fact, the two
sequences can agree at every index save one, where they differ by
just one.

Now consider a single forbidden set.  Suppose the first few terms
suggest a linear recurrence with polynomial coefficients.  Can we
decide whether \emph{some} such recurrence exists?  Again the answer
is negative.  To pass from two classes to one, we show how to recover
a difference of two generating functions from the enumeration of a
single class (Theorem~\ref{convert}).

\smallskip
\subsection{Notation and conventions}
A permutation \ts $\sigma\in S_n$ \ts \defn{contains} a pattern
$\pi\in S_k$ if some subsequence of $\sigma$ has the same relative
order as~$\pi$.  Otherwise $\sigma$ \defn{avoids}~$\pi$.
For a finite set $\cF$ of nonempty patterns, let $\Av_n(\cF)$ be
the set of $\sigma\in S_n$ avoiding every $\pi\in\cF$.  Write
\[
 a_n(\cF)\. :=\. |\Av_n(\cF)|,\qquad
 G_{\cF}(z)\. :=\. \sum_{n\ge0} a_n(\cF)\,z^n .
\]
We include the empty permutation.  A \defn{permutation class} is
a set closed under taking patterns.  It is \defn{finitely based} if
it is of the form \ts $\Av(\cF)=\bigcup_n\Av_n(\cF)$ \ts for a finite
$\cF$.  Its basis consists of the minimal excluded patterns.
Whenever we construct a finitely based class we give a procedure
for finding a finite forbidden list.  One obtains the basis by
discarding redundant patterns.

For two such lists write
\begin{equation}\label{D}
 D_n\. :=\. a_n(\cF_0)-a_n(\cF_1),\qquad
 D(z)\. :=\. G_{\cF_0}(z)-G_{\cF_1}(z).
\end{equation}
They are \defn{Wilf-equivalent} if $D_n=0$ for all~$n$.
The following restriction will occur throughout the paper.
\begin{equation}\label{swap}\tag{*}
 \cF_0=\cG\cup\{\pi\},\quad \cF_1=\cG\cup\{\pi'\},\qquad
 \cG\subset S_k,\quad \pi,\pi'\in S_k\setminus\cG,\quad
 \pi'=\pi(1\,2).
\end{equation}
Here $(1\,2)$ interchanges the first two \emph{positions}.
The integer $k$ is part of the input.

We use the first two levels of the \defn{arithmetical hierarchy}.
For a computable predicate $Q$, the three forms we need are
\[
 \begin{array}{c@{\qquad}l}
  \PiI & \forall s\ Q(x,s),\\
  \Sig & \exists i\ \forall s\ Q(x,i,s),\\
  \Pii & \forall i\ \exists s\ Q(x,i,s).
 \end{array}
\]
Variables range over $\N=\{0,1,\ldots\}$ and finite inputs are encoded by integers.
Completeness is under computable many-one reductions.  For example,
$\Sig$-completeness means that the problem has the second form and
that every predicate of this form can be transformed computably
into an instance with the same answer.  Complements interchange
$\Sig$ and $\Pii$.  Completeness in any of the three classes implies
undecidability, by the halting problem.  When we give several restrictions for a hardness result, they
hold simultaneously.

\smallskip
\subsection{Two forbidden sets}\label{pairs}
Our first theorem answers Vatter's
question~\cite[Question~2.2.5]{Vat06} and proves the conjecture of
Garrabrant and Pak~\cite[Conj.~8.4]{GP}.

\smallskip
\begin{thm}[{\rm \defn{Wilf-equivalence}}]\label{wilf}
Deciding whether \ts $D_n=0$ \ts for every $n$ is $\PiI$-complete.
Deciding whether \ts $D_n=0$ \ts for all sufficiently large $n$ is
$\Sig$-complete.  Both assertions hold for congruence modulo any
fixed $m\ge2$ in place of equality.

Hardness holds under~\eqref{swap} with $D_n\in\{0,1\}$ for every $n$.
For the first assertion at most one term need be nonzero.
\end{thm}

\smallskip
\begin{cor}\label{corwilf}
Wilf-equivalence and eventual Wilf-equivalence are undecidable, both
over the integers and modulo any fixed $m\ge2$, even under~\eqref{swap}.
No computable function of $k$ bounds the first
discrepancy of inequivalent pairs, even if there is only one discrepancy.
\end{cor}

\smallskip
We count \defn{sign changes} after omitting zero terms.  We also
consider \defn{adjacent reversals}, i.e., indices $n$ for which
$D_nD_{n+1}<0$.  Even when every sufficiently large term is $1$ or
$-1$, it is impossible to decide if the order eventually settles down.

\smallskip
\begin{thm}[{\rm \defn{Comparison}}]\label{comparison}
Fix a computable set \ts $\varnothing\ne E\subsetneq\Z$.
Deciding whether $D_n\in E$ eventually is $\Sig$-complete, and
deciding whether $D_n\in E$ infinitely often is $\Pii$-complete.
If $0\in E$, deciding whether $D_n\in E$ for every $n$ is
$\PiI$-complete.  Hardness holds under~\eqref{swap}, with $D_n$
taking only the values $0,u,v$ for any prescribed $u\in E$ and
$v\notin E$.

Finiteness of the number of sign changes is $\Sig$-complete and
infinitude is $\Pii$-complete.  The same holds for adjacent reversals.
Eventual agreement of $D_n$ with a polynomial in $n$ is $\Sig$-complete.
For these last problems one can impose~\eqref{swap} and
\begin{equation}\label{unit}
 |D_n|\le1\quad\text{for every } n,\qquad
 |D_n|=1\quad\text{for every } n\ge2k .
\end{equation}
\end{thm}

\smallskip
\begin{cor}\label{corsign}
The membership problems in Theorem~\ref{comparison} are undecidable.
In particular, it is undecidable whether one avoidance sequence eventually
dominates the other, weakly or strictly, in a prescribed direction
or in either direction.  It is also undecidable whether the two
sequences change order infinitely often, or whether their difference
is eventually polynomial.  For dominance, reversals and polynomiality
one can require~\eqref{swap} and~\eqref{unit}.
\end{cor}

\smallskip
For each choice of $u,v$, we can even fix the two exceptional
patterns in advance, independently of the machine input, if the
common forbidden patterns may have different lengths,
see~$\S$\ref{fixed}.

\smallskip
\subsection{One forbidden set}
For $m\ge2$, let \ts $\nu(m)=\min\{n:m\mid n!\}$.
For $\cF\subseteq S_k$ we have $a_n(\cF)=n!$ for $n<k$.
Thus when $k\ge\nu(m)$ divisibility at every index from $\nu(m)$
on is the strongest possible requirement.  In particular $\nu(2)=2$.

\smallskip
\begin{thm}[{\rm \defn{Divisibility}}]\label{mod}
Fix $m\ge2$.  Given $\cF\subseteq S_k$, it is $\PiI$-complete to
decide whether \ts $m\mid a_n(\cF)$ \ts for all $n\ge\nu(m)$.
Eventual divisibility by $m$ and ultimate periodicity modulo $m$
are each $\Sig$-complete.  For every prime $p$, algebraicity of
$G_{\cF}$ modulo $p$ over $\FF_p(z)$ is $\Sig$-complete.
\end{thm}

\smallskip
\begin{cor}\label{corpar}
All four problems in Theorem~\ref{mod} are undecidable.  In particular,
for a single finite forbidden set it is undecidable whether all counts
from $n=2$ on are even, whether infinitely many are odd, or whether
their parities are ultimately periodic.
\end{cor}

\smallskip
This gives the one-class parity assertion of~\cite[Conj.~8.3]{GP}
with a necessary change in the starting index.  Taken literally
at $n=1$, evenness forces the singleton pattern to be forbidden,
which settles that version immediately.  At $n=0$ the count is always one.

A series $G$ is \defn{D-finite} if it satisfies a nonzero linear
differential equation with polynomial coefficients.  Equivalently,
its coefficients are \defn{P-recursive}, i.e., satisfy a nontrivial
linear recurrence with polynomial coefficients for all sufficiently
large indices~\cite[Thm.~1.5]{Sta80}.  Allowing a nonzero polynomial
relation among $z,G,G',\ldots,G^{(s)}$ gives \defn{differential
algebraicity}.  A series satisfying no such relation is
\defn{differentially transcendental}.

\smallskip
\begin{thm}[{\rm \defn{Generating functions}}]\label{main}
Given $\cF\subseteq S_k$, deciding whether $G_{\cF}$ is rational,
algebraic, D-finite or differentially algebraic over $\Q(z)$
is $\Sig$-complete in each case.

The same reduction works for all four.  Its outputs have either
a rational or a differentially transcendental series.  We can require
the decreasing pattern of length $k$ to belong to $\cF$.
The four assertions also hold for the difference $D(z)$
under~\eqref{swap} and~\eqref{unit}.
\end{thm}

\smallskip
\begin{cor}\label{corgf}
It is undecidable whether a finitely based permutation class has a
rational, algebraic, D-finite or differentially algebraic generating
function.  The same holds for differences of two such series.
In particular, P-recursiveness of the avoidance sequence is undecidable.
\end{cor}

\smallskip
The last assertion answers Open Problem~10.2 in~\cite{GP}.  All
the characteristic zero statements are unchanged over $\mathbb C(z)$.
Indeed, clearing denominators leaves a linear dependence among
finitely many series with rational coefficients.  The corresponding
matrix has the same rank over $\Q$ and over $\mathbb C$, as seen
by its finite minors.

\smallskip
\subsection{Recognizing a given rational function}
One might hope to recover a rational generating function from
a finite basis once its existence is known.  This too is impossible.

\smallskip
\begin{thm}\label{promise}
Testing $G_{\cF}=H$ for a given rational function $H\in\Q(z)$
is $\PiI$-complete.  Hardness holds with $G_{\cF}$ rational.
Wilf-equivalence is also $\PiI$-hard when both generating
functions are rational.  In both problems all forbidden patterns
can have the same length.
\end{thm}

\smallskip
\begin{cor}\label{corpromise}
Even with rationality promised, both Wilf-equivalence and equality
to a given rational function are undecidable.  No algorithm computes
the generating function as a quotient of polynomials from a finite basis
under this promise.
\end{cor}

\smallskip
\subsection{Prior work}\label{prior}
Vatter distinguished two problems already in his thesis.  Problem~2.2.4
in~\cite{Vat06} asks for a characterization of Wilf-equivalence
between \emph{single} patterns.  Question~2.2.5 asks for an algorithm
for arbitrary finite bases.  The distinction matters here.  Even in
the very special case~\eqref{swap}, our proofs use the common set
$\cG$ to impose all the local conditions on a computation.
There is also a related question about equivalence of two finite
\emph{enumeration schemes}~\cite[Question~9.3]{Vat08}.
The input in that problem already supplies a method of enumeration.

Garrabrant and Pak~\cite[Thm.~1.3 and Cor.~8.2]{GP} proved that
agreement modulo two is undecidable and that the first parity
discrepancy admits no computable bound.  Their proof
simulates a two-stack automaton and cancels unwanted terms modulo two.
A large even difference is harmless there.  For Wilf-equivalence we
must cancel it exactly.  The proof of Theorem~\ref{wilf} does this with a bit
attached to each vertex of a path.  The same bit lets us prescribe
the sign of every surviving contribution.

The question of comparison goes back to Stankova and West~\cite{SW}.
They exhibited pairs of single patterns whose counts reverse order,
and conjectured eventual strict ordering modulo Wilf-equivalence
\cite[Conj.~2]{SW}.  For a common ambient class a much stronger
failure of ordering is possible.  Even when ties are excluded from
a specified point onwards, one cannot decide whether there will
be a last reversal.  We return to the singleton questions in
$\S$\ref{single}.

Gessel~\cite[$\S$10]{Ges} proved P-recursiveness for a single
increasing pattern and raised the question for more general
subsequence restrictions.  Noonan and Zeilberger~\cite[p.~382]{NZ}
conjectured P-recursiveness in a setting which also prescribes
numbers of occurrences.  Garrabrant and Pak~\cite[Thm.~1.2]{GP}
disproved the conjecture already for avoidance.  See also the
shorter version~\cite{GPS}.  Well before the counterexample,
Zeilberger had asked for criteria characterizing the classes with
rational, algebraic and D-finite generating functions, see
\cite[p.~2]{EV}.  Theorem~\ref{main} rules out effective criteria
for arbitrary finite bases.

Several useful sufficient conditions \emph{are} decidable.
Albert, Linton and Ru\v skuc~\cite{ALR} characterized regularity of
the insertion encoding for finitely based classes.  In this case the
series is rational, and Vatter~\cite{Vat12} gave an algorithm to
construct the automaton.  Having only finitely many simple permutations
implies algebraicity by Albert and Atkinson~\cite{AA}, and can be
decided by a theorem of Brignall, Ru\v skuc and Vatter~\cite{BRV}.
The case of polynomial growth is particularly instructive,
see~$\S$\ref{poly}.

For differential transcendence, an example with forbidden patterns
of length~$80$ was announced in~\cite[after Thm.~2.21]{Pak}.
Recently, remarkably small examples have been found.  Zinn-Justin~\cite{ZJ}
proved non-D-finiteness for the pair $\{4123,4312\}$ and the triple
$\{4123,4231,4312\}$.  Wang and Zhong~\cite{WZ} proved differential
transcendence for both, and gave another proof for $\{4123,4231\}$,
a case proved by Nistal~\cite{Nis} up to complementation.
Our concern is the uniform decision problem.  For this purpose we
can afford very large forbidden sets.

\smallskip
\subsection{Why is one class harder than two?}\label{strategy}
Suppose that we have constructed two classes whose enumerations
differ once for every successful computation.  If there are only
finitely many successes, the difference of the series is a polynomial.
This tells us nothing about the rationality of either series,
as the case of two identical classes illustrates.

Here is the reduction we use.  For $d\ge3$, let $\cX=\cX(d)$ consist
of permutations in which every entry having a larger entry to its
left has at most $d-1$ smaller entries to its right.  We write
$C(z)$ for the generating function of a class $\cC$, and similarly
for other calligraphic letters.

\smallskip
\begin{thm}[{\rm \defn{From two classes to one}}]\label{convert}
Given $d$ and finite bases for two nonempty classes
$\cC_0,\cC_1\subseteq\cX(d)$, one can construct a finite basis for
a class $\cV$ and rational functions $U_1,U_2\in\Q(z)$ such that
\begin{equation}\label{bridge}
 V(z)\. =\. U_1(z)+U_2(z)\bigl(C_0(z)-C_1(z)\bigr),\qquad U_2\ne0 .
\end{equation}
\end{thm}

\smallskip
We realize subtraction by counting a complement.
For a fixed sufficiently large $r$, we mark the lexicographically
first $r$-tuple of positions inducing a pattern outside $\cC_1$.
This counts each member of the complement once in lengths at least $r$.
The existence of an earlier such tuple can itself be certified by
a bounded number of entries.  The price is an extra generating function coming from
permutations which have lost part of the mark.  For divisibility
we can arrange for these terms to vanish modulo~$m$.

For rationality, we arrange that the extra terms belong to a fixed
quadratic field $\Q(z,\sqrt{\Delta})$.  It then suffices to cancel
the coefficient of $\sqrt{\Delta}$.  The difficulty is that we
can only \emph{add} families of permutations.  Lemma~\ref{cone}
shows how four families suffice to realize either sign.

\smallskip
\subsection{Structure of the paper}
In Section~\ref{machine} we encode computations by words with two
readings.  Sections~\ref{transfer} and~\ref{decisions} give an exact
counting identity and prove Theorems~\ref{wilf} and~\ref{comparison}.  Section~\ref{hosts}
introduces the quadratic generating functions.  Section~\ref{trim}
proves the divisibility theorem and reduces~\eqref{bridge} to a
cancellation problem.  We solve it in Sections~\ref{prefix}--\ref{finish}
and complete the proofs of Theorems~\ref{main} and~\ref{promise}.  We conclude with
final remarks in Section~\ref{remarks}.

\section{Computations and gaps}\label{machine}

\subsection{Signals}
We use a deterministic Turing machine with a distinguished state.
A visit to this state is called a \defn{signal}.

\smallskip
\begin{lem}\label{computability}
Absence of signals is $\PiI$-complete, even for machines signaling
at most once.  Finiteness of the number of signals is $\Sig$-complete
and infinitude is $\Pii$-complete.
\end{lem}

\begin{proof}
The upper bounds follow by simulating any specified finite number
of steps.  For \ts $\forall s\, Q(x,s)$, signal once upon finding the
first counterexample, and never again.  For
\ts $\exists i\,\forall s\,Q(x,i,s)$, start with $i=0$ and search
for an $s$ with $\neg Q(x,i,s)$.  On finding one, signal once and
continue with $i+1$.  There are only finitely many signals exactly
when one search continues forever.  Complementing proves the last
assertion.
\end{proof}

\smallskip
\subsection{Two readings}
For a finite alphabet $\Gamma$, take two copies of its letters,
denoted by $A_a,B_a$ for $a\in\Gamma$.  For a word $w$ in these
letters let $p_A(w)$ be the word obtained by erasing all $B$-letters
and removing the tags from the $A$-letters.  Define $p_B$ similarly.
Call $w$ \defn{matched} if $p_A(w)=p_B(w)$, and let $\ell(w)$ be
the common length in this case.  Write $A(u)$ for the word $u$ with
all letters tagged $A$, and similarly for $B(u)$.

Write a configuration as a tape word between endmarkers with the state
immediately before the scanned symbol.  Use a one-sided tape, keeping
all cells initially present or visited and appending one blank when
necessary.  Syntactically valid configurations form a regular language, as do those
in the signal state.  Use a fresh separator $\#$.

Let $H$ consist of encodings of single steps $C\to D$ with projections
$p_B$ and $p_A$ reading $C\#$ and $D\#$, respectively.  To specify a unique
encoding, write $C=xuy$, $D=xvy$, using the local replacement
$u\to v$ at the head.  Copy each unchanged symbol $a$ as $B_aA_a$,
write the replacement as $B(u)A(v)$, and finish with $B_\#A_\#$.
For example, a right move writing $b$ in state $q$ on symbol $a$ and
entering state $r$ replaces $qa$ by $br$ when another cell follows,
and $qa]$ by $br\sqcup]$ at the right end, where $\sqcup$ is blank.
A left move replaces $cqa$ by $rcb$ for the preceding tape symbol $c$,
with $[qa$ replaced by $[rb$ at the left end.  A stationary move replaces
$qa$ by $rb$.  These finitely many rules, with unchanged tape on
either side, give a regular language $H$.  The unique state symbol
and the boundary conventions determine the replacement site.

Starting at the initial configuration $K_0$, take the regular language
\[
 \cL \. = \. A(K_0\#)\, H^*\,\{B(F\#): F\text{ is a signal configuration}\}.
\]
For $t$ steps $X_i\to Y_i$, equality of the two projections reads
\[
 K_0\#Y_1\#\cdots Y_t\# \.=\. X_1\#\cdots X_t\#F\# .
\]
Comparing the successive fields forces precisely the first $t$ steps
of the computation, ending in $F$.  The same holds for $t=0$ with
$F=K_0$.  Determinism and the prescribed encoding give one word per
signal.  Writing $K_i$ for the configuration after $i$ steps, the
common length of the word for a signal at time $t$ is
\[
 \ell_t\. =\. \sum_{i=0}^t (|K_i|+1).
\]

Call a word \defn{admissible} if it is matched and in every prefix
the number of $A$'s is at least the number of $B$'s.  For a matched
word this says precisely that each $A$ precedes the $B$ of the same
rank in the other reading.  Every matched
word of $\cL$ is admissible.  Indeed, at the start of a step the
excess of $A$'s is the length of the current configuration with its
separator.  During the step at most that many $B$'s are read.
The final string of $B$'s uses up the remaining excess.

\smallskip
\subsection{Spacing the signals}
When needed, we arrange that at successive signal times $t_j$,
\begin{equation}\label{lac}
 \ell_{t_{j+1}}/\ell_{t_j}\. \longrightarrow\. \infty
 \qquad\text{if there are infinitely many signals.}
\end{equation}
Keep a count of the stage on the tape, so that the configurations
at signals are distinct.  After a signal with $s$ tape cells, wait
at least $2^{s^2}$ steps before resuming the computation.  For
example, mark the right edge of the allocated tape and use a binary
counter on $s^2$ fresh cells.  The signal instruction is executed
only once per successful stage.

In an infinite sequence of signals no configuration can repeat,
since determinism would then give an eventually periodic run.
The allocated tape never shrinks.  Up to a signal with $s$ tape cells
there are at most $C^s$ possible configurations, for a constant
$C$ depending on the machine.  Thus $\ell_{t_j}=O(sC^s)$, whereas
$\ell_{t_{j+1}}\ge2^{s^2}$.  Since $s$ tends to infinity, this
proves~\eqref{lac}.

\smallskip
\subsection{A gap argument}
We include the short argument for the special case of the differential
gap theorem that we need, cf.~\cite{LR}.  Write $\theta=z\,d/dz$.

\smallskip
\begin{lem}\label{gaps}
Let $0<n_1<n_2<\cdots$, with $n_{j+1}/n_j\to\infty$.
Then \ts $A=\sum_{j\ge1}z^{n_j}$ \ts is differentially transcendental
over $\Q(z)$.  Over any field it is transcendental over the field
of rational functions in~$z$.
\end{lem}

\begin{proof}
Write $A_j=\sum_{i\le j}z^{n_i}$.  Suppose that
\[
 P[A]\. :=\. P(z,A,\theta A,\ldots,\theta^s A)\. =\. 0
\]
for a nonzero polynomial $P(z,Y_0,\ldots,Y_s)$ of total degree $e$
in the $Y$'s.  Over characteristic zero we may use $\theta$ in place
of ordinary derivatives by an invertible triangular change of variables
over $\Q(z)$.  We have
\[
 P[A_j]\equiv0\pmod {z^{n_{j+1}}},\qquad
 \deg P[A_j]\le\deg_z P+e n_j<n_{j+1}
\]
for all large $j$.  Thus $P[A_j]=0$.  For $s=0$ this already gives
infinitely many distinct roots of a fixed nonzero polynomial over
the rational function field, in any characteristic.

In characteristic zero choose $P$ with $e$ minimal and write
$P_i=\partial P/\partial Y_i$.  Set $N=n_{j+1}$.  Since
$\theta^i(A_{j+1}-A_j)=N^iz^N$, expansion to first order gives
\[
 0\. =\. \frac{P[A_{j+1}]-P[A_j]}{z^N}
 \. \equiv\. \sum_{i=0}^s N^i P_i[A]\pmod {z^N}.
\]
Here we used $A_j\equiv A\bmod z^N$.  Each fixed coefficient
on the right is a polynomial in $N$ vanishing for infinitely many $N$.
Thus every $P_i[A]=0$.  Some $P_i$ is nonzero, contradicting minimality.
\end{proof}

\smallskip
We will use the following observation repeatedly.  For $U_1,U_2\in\Q(z)$,
$U_2\ne0$, the change \ts $A\mapsto U_1+U_2 A$ \ts preserves
differential transcendence.  Indeed the induced affine change of
the variables $Y_i$ is triangular with diagonal entries~$U_2$.
In particular, finite changes to a sequence do not affect the
dichotomy between rationality and differential transcendence.

\section{An exact counting identity}\label{transfer}

\subsection{The statement}
Take a finite list of regular languages $\cL_j$ of nonempty tagged
words as in Section~\ref{machine}.  Repetitions are allowed.
Give each language a sign $\eps_j\in\{1,-1\}$ and a shift
$s_j\in\N$.  Let $\cL_j^\circ$ be the set of its admissible words.
Fix a deterministic finite automaton for each language.
The list may depend on the even integer $g=2p$ below.

\smallskip
\begin{lem}\label{encoding}
Let $p\ge7$, \ts $0\le s_j\le 2g+2$, and suppose $(p-5)!$ is at
least the number of labels specified in~$\S$\ref{codes}.  There
is an effective construction of a pair satisfying~\eqref{swap},
with $k=6g$, for which
\begin{equation}\label{identity}
 D(z)\. =\. \sum_j \eps_j z^{k+1+s_j}
       \sum_{w\in\cL_j^\circ} z^{(2g+3)\ell(w)} .
\end{equation}
The same difference is realized by two effectively finitely based
classes $\cC_0,\cC_1\subseteq\cX(3g)$, allowing shorter common
forbidden patterns.
\end{lem}

\smallskip
We use one point for each pair of corresponding letters.  Its
horizontal position locates the $A$ and its vertical position
locates the $B$.  The difficulty is that a
forbidden pattern can prohibit an extra point, but cannot require
the presence of a missing one.  A match can certify two edges of a path.  If the path breaks,
flipping the bits in one component makes the two counts cancel.

\smallskip
\subsection{Labels and codes}\label{codes}
Take disjoint copies of the automata.  Besides $S$ and $T$, use
one label for each transition, recording its automaton, source,
tagged letter and target.  From $S$ one may go to any transition out
of an initial state.  From a transition one may go to a transition
whose source is its target, or to $T$ if the target is accepting.
Thus walks from $S$ to $T$ correspond bijectively to pairs $(j,w)$
with $w\in\cL_j$.

Attach a bit to each label, fixing the bit of $T$ at zero.
As in~\cite[$\S$4]{GP}, we encode labels by simple permutations.
For each label choose a different ordering $\tau$ of $6,8,\ldots,g-6$.
Use the code
\[
 (2,4,g-2,g-4,\tau,g,1,3,\ldots,g-1)
\]
for bit zero, and interchange $2,4$ for bit one.
There are $(p-5)!$ choices of $\tau$.  Every code contains $4321$,
as witnessed by $g-2,g-4,\tau(1),1$.

An \defn{interval} consists of consecutive positions with consecutive
values.  Each code is \defn{simple}, i.e., its only nonempty intervals
are singletons and the entire code.  Indeed an interval of size at
least two meets both halves by parity, hence contains $g$ and $1$.
Call each occurrence of a code a \defn{block}.  Require every block
to be an interval, forbidding a code together with a point splitting
it in either coordinate order.

\smallskip
\begin{lem}\label{exchange}
The blocks are disjoint.  Changing a free bit preserves the interval
requirement, the block locations and membership in $\cX(3g)$.
\end{lem}

\begin{proof}
The intersection of two blocks is an interval in both, so a
proper overlap could only be one point, extreme in both orders.
Its removal would leave an interval of size $g-1$.  Any new code
occurrence crossing the changed block would use just one of its
entries by simplicity.  Any old entry there would have given the
same overlap.

Call an entry a \defn{record} if it exceeds all preceding entries.
Only the first two entries of the block can change their status
as records or their numbers of later smaller entries.  Each has
at most three later smaller entries inside the block.  The fourth
entry is always a nonrecord with at least three such entries,
namely $1,3,5$.  The exterior contribution is the same throughout
the block, so the fourth entry already detects either possible
violation of the rule for $\cX(3g)$.
\end{proof}

\smallskip
\subsection{Witnesses and matches}
Draw a permutation in $\cX(3g)$ with coordinates $(x,y)$ for position
and value.  Compare a point to a block only when the comparison holds
for the whole block.  Require the blocks to be increasing in both
orders.  Each of $S,T$ occurs at most once and must be first,
respectively last, when present.

A point is \defn{northwest} of another if it lies to its left and
above it.  A point \defn{witnesses} a pair of blocks $u,v$ if both are northwest
of it, with $u$ preceding $v$.  Forbid three blocks northwest of a
point.  Thus every witnessed pair is consecutive.  Call a point a
\defn{match} if it is northwest of some block.  Neither a witness
nor a match can belong to a block, and no point can be both,
since the blocks are increasing.

Require the matches to increase and, when $S,T$ occur, to lie
between them in both orders.  For each witnessed pair $u,v$ consider
the open gaps between the blocks in the two orders.
\begin{itemize}
\item A match in the $x$-gap must be its last point in $x$-order,
and $u$ must carry an $A$-letter.
\item A match in the $y$-gap must be its first point in $y$-order,
and $u$ must carry a $B$-letter.
\item If a match belongs to two such gaps, the corresponding letters
must agree after erasing tags.
\end{itemize}
In particular, each gap has at most one match.  See Figure~\ref{fig:word}.

\smallskip
\subsection{Bounds and bits}
Impose three more conditions.  Those involving $S$ or $T$ apply
only when the indicated block occurs.
\begin{itemize}
\item No inversion starts before $S$.  Thus the entries before $S$
are the smallest values in increasing order.  If $S$
and a transition of automaton $j$ occur, at most $s_j$ entries precede $S$.
\item The $x$-gap of a witnessed pair $u,v$ has size at most
\begin{equation}\label{bound}
 \mathbf1_{\{u\ne S\}}+\mathbf1_{\{u\text{ carries an }A\text{-letter}\}}.
\end{equation}
\item The points to the right of $T$ increase.  At most one lies
below $T$ and at most $4g$ lie above it.
\end{itemize}

Draw a graph on the blocks.  Join a witnessed pair $u,v$ if the
labels form an allowed step and the following test succeeds.
For $u=S$ and $v$ in automaton $j$, there must be at least $s_j$
entries before $S$.  For $u$ a transition there must be a match
in one of the two gaps.  Along an edge the bits must agree, except
on the step from $S$ into an automaton with $\eps_j=-1$, where
they must differ.

All these conditions are imposed by a finite common forbidden list
$\cG_*$ of lengths at most $k=6g$.  Retain $g$ entries for a block,
$2g+1$ for a witnessed pair, and $g+1$ for a match with a block
certifying it.  A disagreement of letters uses at most $5g+3$
entries.  A violation of the bit rule takes at most
$2g+1+\max(s_j,g+1)$ entries.  For an upper bound retain one more
entry than allowed together with the specified blocks and witnesses.
In particular the bound above and to the right of $T$ needs $5g+1$
entries.  A violation of the rule for $\cX(3g)$ uses $3g+2$ entries.
List all relative orders displaying these violations.  In an
extension satisfying the interval requirement each certificate
persists.  No test has to certify a missing match.

Changing a bit preserves all tests except the bit rule, by
Lemma~\ref{exchange}.  Indeed the gap tests involve only points
outside the blocks.  Write $\oplus$ for concatenation in
successively higher ranges of values, and $\iota_m$ for the increasing
permutation of length $m$.  Using the indicated codes, let
\[
 \pi_b\. =\. S_b\oplus T\oplus\iota_{4g},\qquad
 \cC_b\. =\. \Av(\cG_*\cup\{\pi_{1-b}\}),\qquad b=0,1 .
\]
Thus the exceptional prohibition fixes the bit of $S$ to $b$ when
$S,T$ occur with $4g$ points northeast of $T$.  Otherwise it has
no effect.

\smallskip
\subsection{Cancellation}
Forget just the bits in permutations satisfying the common rules
independent of bits.  Retain all block intervals, labels, and entries
outside the blocks.  By Lemma~\ref{exchange}, before the edge conditions are imposed
every assignment of the free bits occurs once.
When the exceptional condition is inactive the counts agree.  When it
is active and $S,T$ are disconnected, flipping the bits in the component
of $S$ pairs the assignments counted on the two sides.

Otherwise every consecutive pair is joined, since our graph is a
subgraph of a path with endpoints $S,T$.  Working backwards from $T$ gives a unique assignment.
If the first edge enters automaton $j$, the bit at $S$ is zero
for $\eps_j=1$ and one for $\eps_j=-1$.
Thus the contribution to the difference at this length is
$\eps_j$.  Write
\[
 U_0=S,\quad U_1,\ldots,U_{t-1},\quad U_t=T .
\]
The transitions spell a word of $\cL_j$.  Each $A$ forces exactly
one match in its $x$-gap, and each $B$ one in its $y$-gap.  Every
match occurs in both readings and their orders agree.  If its two
gaps start at $U_i$ and $U_s$, respectively, it lies above and to
the left of a block precisely when $i<s$.  Thus the word is
admissible and $t=2\ell+1$ for its common length~$\ell$.

Choose a witness $W_i$ for each $U_i,U_{i+1}$.  They are distinct.
The exclusion of three blocks above and to the left gives
\[
 x(U_{i+1})<x(W_i)<x(U_{i+2}),\qquad
 y(U_{i-1})<y(W_i)<y(U_i),
\]
omitting nonexistent endpoints.  There are exactly $s_j$ entries
before $S$ by the first edge.  For $i<t$ the $x$-gap after $U_i$
contains $W_{i-1}$ if $i\ge1$ and a match if $U_i$ carries an $A$.
These fill~\eqref{bound} exactly.  The last witness and the $4g$ points northeast of $T$ fill both
bounds to its right.  The witness must come first, since the
points to the right of $T$ increase.  There are no other entries.

\smallskip
\subsection{Reconstruction}
Conversely, given $j$ and $w\in\cL_j^\circ$, determinism fixes the
labels.  Place $U_i$ at $(i,i)$ and $W_i$ at $(i+5/4,i-1/4)$.
For partners at $U_i,U_s$ place a point at $(i+1/2,s+1/2)$.
Place the final $4g$ points at $(t+i,t+i)$ for $1\le i\le4g$.
These two coordinate orders are forced by the gaps and the ordering
rules within them.  See Figure~\ref{fig:word}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.78cm,y=0.65cm,font=\small]
\foreach \i in {0,...,7}{
  \draw[black!17,thin] (\i,0) -- (\i,7) (0,\i) -- (7,\i);
}
\foreach \i/\j/\a in {1.5/3.5/a,2.5/5.5/b,4.5/6.5/a}{
  \draw[darkblue!65,densely dashed] (\i,\j) -- (\i,-.55) (\i,\j) -- (-.55,\j);
  \node[below,inner sep=2pt,darkblue] at (\i,-.55) {$\a$};
  \node[left,inner sep=2pt,darkblue] at (-.55,\j) {$\a$};
  \fill[darkblue] (\i,\j) circle (2.55pt);
}
\foreach \i in {0,...,7}{
  \fill (\i,\i) +(-2pt,-2pt) rectangle +(2pt,2pt);
}
\foreach \i in {0,...,6}{
  \fill[darkred] (\i+1.25,\i-0.25) +(0,3pt) -- +(2.7pt,-2pt) -- +(-2.7pt,-2pt) -- cycle;
}
\node[left,inner sep=4pt] at (0,0) {$S$};
\node[right,inner sep=4pt] at (7,7) {$T$};
\end{tikzpicture}
\hspace{5mm}
\begin{minipage}[b]{.52\textwidth}
\small
\refstepcounter{figure}\label{fig:word}\textbf{Figure~\thefigure.} The transition labels between $S$ and $T$
spell the matched word
\[
  w \. = \. A_a\,A_b\,B_a\,A_a\,B_b\,B_a .
\]
The squares represent blocks.  Each triangle witnesses the
two squares northwest of it.  Each blue dot lies in the horizontal
position gap of an $A$-letter and the vertical gap of a $B$-letter.
Reading the dots in either order gives $aba$.

\smallskip
We omit the $s_j$ initial and $4g$ final points.
After inflation the length is $12g+10+s_j$.
\par\vspace{3pt}
\end{minipage}
\end{figure}

Inflate just the $U_i$ to their codes and prepend the $s_j$ smallest
values in increasing order.  A code crossing an intended block uses
only one of its entries by simplicity.  Any unintended code would
therefore give $4321$ before inflation.  This is impossible since the
diagram is a union of three increasing sequences, namely the $U_i$
with the prefix and suffix, the witnesses, and the matches.

These are precisely the required witnesses and matches.  Each match
is a record since $i<s$ and the matches increase.  Only $W_{i-1}$
and $W_i$, when defined, can lie later than and below $U_i$.
A witness has no later smaller point.  Thus a nonrecord has at
most $(g-1)+2<3g$ later smaller entries.  The length is
\[
 s_j+g(t+1)+t+\ell+4g\. =\. s_j+k+1+(2g+3)\ell .
\]
This proves~\eqref{identity} for $\cC_0,\cC_1$.

\smallskip
\subsection{Making all lengths equal}\label{common}
For a list of forbidden patterns of lengths at most $k$, replace
it by the set of all $k$-permutations containing at least one of
them.  The counts at $n\ge k$ are unchanged since any occurrence
can be extended to $k$ positions.  Apply this to $\cG_*$ with $k=6g$.
The exceptional patterns $\pi_0,\pi_1$ already have length $k$ and
both pass the common rules.  Indeed their diagrams are increasing
before inflation and there is no witnessed pair.  For $n<k$ the
two counts coincide both before and after replacement.  This proves
Lemma~\ref{encoding}.\hfill$\square$

\section{Decision problems for two classes}\label{decisions}

\subsection{Two prescribed values}
Here is the consequence of Lemma~\ref{encoding} we will use.
Given a machine with a signal state and arbitrary integers $u,v$, we can
construct a pair satisfying~\eqref{swap} with $k=6g$ such that
\begin{equation}\label{master}
 D(z)\. =\. u\,\frac{z^{8g+4}}{1-z}
       +(v-u)\sum_{t\text{ a signal time}} z^{N_t},
 \qquad N_t=k+1+(2g+3)\ell_t .
\end{equation}
Thus $D_n$ is zero up to length $8g+3$, then $u$ except for the
value $v$ at the signal lengths $N_t$.  This also holds for the
classes in $\cX(3g)$ before making all forbidden lengths equal.

Indeed, for a fixed letter $a$ the regular language
$\{A_a^iB_a^j:i,j\ge1\}$ has one admissible word of each common
length $\ell\ge1$.  For every shift $0,\ldots,2g+2$ take $|u|$ copies
with the sign of $u$, omitting zero multiplicities.  For each $\ell$
these shifts fill $2g+3$ consecutive lengths.  The intervals follow
one another starting at $8g+4$.  Add $|v-u|$ copies of the machine
language with shift zero and sign $\sg(v-u)$.  The number of labels
is bounded by a computable linear function of $g$, so a sufficiently
large even $g$ can be found.  The exponents $N_t$ are distinct and
separated by at least $2g+3$.  They exceed $2k=12g$ since the
initial configuration with its separator has length at least three.

\smallskip
\subsection{Proof of Theorems~\ref{wilf} and~\ref{comparison}}
Each $D_n$ can be computed by finite enumeration.  A condition on
every term therefore gives a $\PiI$ upper bound, and a condition
on every term after some index gives a $\Sig$ upper bound.
Infinitely many occurrences have the form
$\forall N\,\exists n\ge N$.  For infinitely many sign changes
use \ts $\forall N\,\exists n,j\ge N$ \ts with $D_n>0>D_j$.
For adjacent reversals use the condition $D_nD_{n+1}<0$ instead.

In~\eqref{master} take $u=0$, $v=1$.  Equality at all indices
is equivalent to no signal, and eventual equality to finitely many
signals.  This remains true modulo every $m\ge2$.  Apply
Lemma~\ref{computability}, using at most one signal for the
first problem.  This proves Theorem~\ref{wilf} and, by finite
enumeration up to any proposed bound, Corollary~\ref{corwilf}.

For $u\in E$, $v\notin E$, eventual membership in $E$ is equivalent
to finitely many signals.  If $0\in E$, membership at every index
is equivalent to no signal.  Interchanging $u,v$ makes infinitely
many visits to $E$ equivalent to infinitely many signals.

Finally, with $u=1$, $v=-1$, the negative terms are isolated,
each flanked by two positive terms.  Every signal contributes two
adjacent reversals.  There are no other sign changes, and~\eqref{unit}
holds.  With finitely many signals $D_n$ is eventually positive,
and with infinitely many neither weak ordering holds eventually.
A bounded sequence eventually agrees with a polynomial exactly
when it is eventually constant.  Thus the same example also proves
hardness for eventual polynomiality.  For the upper bound, guess a
rational polynomial and a cutoff, then test every later term.
Rational coefficients suffice by interpolation.  This proves
Theorem~\ref{comparison} and Corollary~\ref{corsign}.
\hfill$\square$

\smallskip
\subsection{Generating functions of differences}\label{upper}
We give the upper bounds in Theorem~\ref{main} for both $D(z)$
and $G_{\cF}(z)$.  Guess a rational expression, a nonzero polynomial
equation, a nonzero linear differential equation, or a nonzero
differential polynomial, respectively.  All the data can be taken
integral after clearing denominators.  Checking the identity at
each coefficient gives one universal quantifier after the existential
quantifier for the data.  Thus all four problems belong to $\Sig$.

With $u=1$, $v=-1$, use~\eqref{lac} in~\eqref{master}.
If the signal set is finite then $D(z)$ is rational.  Otherwise
the ratios of successive exponents in the sum tend to infinity,
so $D(z)$ is differentially transcendental by Lemma~\ref{gaps}.
Since rational series are algebraic, algebraic series are D-finite
and D-finite series are differentially algebraic, the same reduction
proves all four hardness results for $D(z)$.  For the middle
inclusion, differentiating the minimal polynomial keeps all derivatives
in the same finite extension of $\Q(z)$.

\smallskip
\subsection{Fixing the exceptional patterns}\label{fixed}
One can keep the two exceptional patterns fixed if the common
forbidden list is allowed to use several lengths.  We give details
since replacing that list by patterns of a single larger length
might change equality at small indices.

Use a fixed universal machine with one designated visit per
simulated signal.  Allow every initial configuration in a fixed
regular binary input format in place of $K_0$ in the language of
Section~\ref{machine}.  This fixes the automata and allows us to
fix $g$ once for $u,v$ in any given finite set, for example
$\{-1,0,1\}$.  To prescribe a particular initial configuration $K_0$,
require the word in each machine copy to start with $A(K_0\#)$
whenever a path contributes.

For each machine copy forbid a witnessed walk starting at $S$,
entering that copy and spelling a wrong letter in the prescribed
prefix or reaching $T$ prematurely.  Retain the
prefix through the error with one witness per step, using all
bit choices.  There are finitely many such tests.  Witnessed pairs
are consecutive, so the tests preserve exactly the desired complete
walks.  They are independent of bits, hence the cancellation is
unchanged.  Neither exceptional pattern contains a transition block.
This proves the assertion, with the same $k$ in~\eqref{unit} now
denoting the fixed length of the two exceptional patterns.

\section{A family of quadratic generating functions}\label{hosts}

We now turn to Theorem~\ref{convert}.  We need a class containing
both $\cC_0$ and $\cC_1$ whose generating function we can compute.
We will use several enlargements of $\cX(d)$.  Their series belong
to the same quadratic field, where a single linear map detects
rationality.

\smallskip
\subsection{Conventions}
For permutations $\alpha,\beta$, the \defn{direct sum} $\alpha\oplus\beta$
lists $\alpha$ followed by $\beta$ with all entries of $\beta$ increased
by $|\alpha|$.  In the \defn{skew sum} $\alpha\ominus\beta$, the first
part instead lies above the second.  These operations on sets take
all possible results, with a single permutation standing for a singleton.
An indecomposable permutation will mean a nonempty one which cannot be
split into two nonempty direct summands.  Every permutation is a unique
sum of indecomposable \defn{components}, obtained by cutting after every
initial segment whose values are the smallest possible.

\smallskip
\subsection{Records}\label{ssrecords}
Fix an integer $d\ge3$.  For $\ell=d-1$ or $\ell\ge d+1$, let
\[
 m_i\. = \. \begin{cases}
 \min(i,d+1) & \text{if }i\le\ell,\\
 \min(i,d)   & \text{if }i>\ell .
 \end{cases}
\]
Read a permutation from left to right.  At each step let $M$ be the
largest entry seen so far, initially zero, and $i$ the number of
unread entries below $M$.  In the class $\mathcal X_\ell$ the next
entry must be a record or one of the $m_i$ smallest of these $i$ entries.
Write $F_\ell$ for its generating function, including the empty permutation.
Abbreviate $\mathcal X_{d-1},\mathcal X_{d+1}$ to
$\mathcal X,\mathcal X_*$ and $F_{d-1},F_{d+1}$ to $F,F_*$.
In $\mathcal X$ every nonrecord has at most $d-1$ smaller entries
to its right.

The rank of a nonrecord among the $i$ entries is one plus the
number of smaller entries to its right.  Thus a violation occurs at rank
at least $d+2$, or at rank at least $d+1$ with $i>\ell$.
Both conditions persist on passing to a larger permutation containing
the given one.  To witness a violation retain $M$, the offending entry
and $d+1$ or $d$ smaller entries to its right, respectively.  In the
second case retain just enough further unread entries below $M$
to give $i>\ell$.
This gives an effective finite basis.  Writing $\delta_j$ for the
decreasing permutation of length $j$, we have
$\delta_{d+3}\notin\mathcal X_\ell$ and $\delta_{d+2}\notin\mathcal X$.
For $h\ge d+1$ we have $\cX\subseteq\cX_*\subseteq\cX_h$ and
$\delta_{d+2}\in\cX_*$.  The record rule applies separately to
the two parts of a direct sum, so all these classes are sum closed.

\smallskip
\subsection{Excursions}
Use $i$ as a height, starting and ending at zero.  A record increases
the height by any $k\ge0$, with one choice, while a nonrecord decreases
it by one, with $m_i$ choices.  These instructions are reversible.
On a path of length $n$ ending at zero, start with $1,\ldots,n$ unused
and take $M=0$.  A rise by $k$ selects $M+k+1$, which exists since
the height after the rise cannot exceed the number of remaining steps.
A down step selects the indicated rank.

Let $E_i$ be the generating function for paths from $i$ to $i$ staying at or above $i$.
After a first rise by $k$ split the path at the first descents to
the successive lower levels.  Each descent is preceded by an
excursion at its starting level.  Dividing out the final excursion
at level $i$ gives
\[
 1-E_i^{-1}\. =\. z\sum_{k\ge0}\prod_{t=1}^k
                  \bigl(zm_{i+t}E_{i+t}\bigr).
\]
Separating the initial term and using the same identity at $i+1$ gives
\[
 E_i\. =\. f_{m_{i+1}}(E_{i+1}),\qquad
 f_j(x)\. =\. \frac1{A_j-jzx},\qquad A_j\. =\. 1+(j-1)z .
\]
All $E_i$ with $i\ge\ell$ are equal to the series
$E=(A_d-\sqrt{\Delta})/(2dz)$, where $\Delta=A_d^2-4dz$.
Indeed $E=f_d(E)$ and $E(0)=1$.  In particular,
$F_\ell=E_0=f_{m_1}\circ\cdots\circ f_{m_\ell}(E)$.

\smallskip
\subsection{Conjugation}
The polynomial $\Delta$ has two distinct roots.  For
$H\in\Q(z,\sqrt{\Delta})$ let $\bar H$ denote its conjugate.
To evaluate the composition above, write
\[
 \begin{pmatrix} a_\ell&b_\ell\\ c_\ell&e_\ell\end{pmatrix}
 \. =\. \prod_{i=1}^{\ell}
 \begin{pmatrix}0&1\\-m_i z&A_{m_i}\end{pmatrix},
 \quad W_\ell\. =\. \prod_{i=1}^{\ell}m_i,\quad
 D_\ell\. =\. d e_\ell^2+\frac{c_\ell}{z}(A_de_\ell+c_\ell).
\]
The matrices are multiplied in increasing order from left to right,
so $F_\ell=(a_\ell E+b_\ell)/(c_\ell E+e_\ell)$.
The determinant is $W_\ell z^\ell$ and
$d(c_\ell E+e_\ell)(c_\ell\bar E+e_\ell)=D_\ell$.  Subtracting
the two linear fractional expressions gives
\begin{equation}\label{hostdiff}
 F_\ell-\bar F_\ell\. =\. -\frac{W_\ell z^{\ell-1}\sqrt{\Delta}}{D_\ell}.
\end{equation}
For the successive factors with $m_i=i$ the bottom row through
factor $i$ is $(-iz,1)$ by induction.  Thus $D_{d-1}=1$ and
$D_{d+1}=-1+2(d+1)z$.  Define
\[
 \lambda(H)\. =\. \frac{H-\bar H}{F-\bar F},\qquad
 a\. =\.2(d+1),\qquad c\. =\.d(d+1).
\]
The map $\lambda$ is $\Q(z)$-linear, takes values in $\Q(z)$ and
has kernel $\Q(z)$.  In particular,
\[
 \lambda(F)\. =\. 1,\qquad \lambda(F_*)\. =\. q\. :=\.
 -\frac{cz^2}{1-az}.
\]

\smallskip
\begin{lem}\label{est}
Fix an integer $s\ge0$ and let $\theta=z\,d/dz$.  For $h\ge d+1$ we have
\[
 \lambda(\theta^j F_h)\. =\. \frac{N_{hj}}{P_h},
 \qquad 0\le j\le s ,
\]
where $P_h,N_{hj}\in\mathbb Z[z]$, $P_h(0)=1$ and
$z^{h-d+1}$ divides $N_{hj}$.  The degrees are $O(h)$ and the
sums of the absolute coefficients are $\exp(O(h))$.  The coefficients
of $1/P_h$ through degree $h$ are also bounded in absolute value
by $\exp(O(h))$.  All these polynomials are effective.
\end{lem}

\begin{proof}
Let $v=d+1$.  Since $e_h(0)=1$ and $c_h/z$ has constant term
$-v$ by the last matrix factor, we have $D_h(0)=d-v=-1$.
Conjugation commutes with $\theta$.  By~\eqref{hostdiff},
$\lambda(F_h)=d v^{h-d} z^{h-d+1}/D_h$ and
\[
 \lambda(\theta H)\. =\. \theta\lambda(H)
 +\left(d-2+\frac{\theta\Delta}{2\Delta}\right)\lambda(H).
\]
Since $\theta\Delta$ has even coefficients, we can take
$P_h=\Delta^s(-D_h)^{s+1}$ with integral numerators divisible by
the stated power of $z$.  The matrix product gives the degree and
coefficient bounds for $D_h$, as each factor comes from a fixed
finite list.  The displayed recursion preserves these bounds for
fixed $s$, since differentiation multiplies the coefficient norm
by at most the degree.

For the reciprocal bound, apply the fractional linear maps in
reverse order, starting with $E$ or $\bar E$.  The first denominator
$A_v-vzx$ tends to $1$ or $1-v/d=-1/d$, respectively, as $z\to0$.
On a fixed small disk both have modulus at least $1/(2d)$,
so the first images have modulus at most $2d$.  Shrink the disk so that
\[
 |A_j-jzx|\ge\tfrac12
 \qquad (1\le j\le v,\ |x|\le 2d),\qquad |\Delta|\ge\tfrac12 .
\]
The same bound on the images holds at every step.  Since
$c_h x+e_h$ is the product of the successive denominators starting
at $x$, we have $|D_h|\ge d(2d)^{-2h}$.  Hence $1/P_h$ is analytic
and bounded by $\exp(O(h))$ on this disk.  Cauchy's estimate gives
the result.
\end{proof}
\section{Counting the complement by marking an occurrence}\label{trim}

Let $\mathcal C_0,\mathcal C_1\subseteq\mathcal X$ have effective finite
bases and write $D=C_0-C_1$.  Choose $r\ge2$ at least as large as the
lengths of all patterns in the two bases.  For $h\ge d+1$ we construct
two finitely based classes $\mathcal Z\subseteq\mathcal Y$ such that
\begin{equation}\label{trimdiff}
 Y,\, Z_0\.\in\.\mathbb Q(z,\sqrt{\Delta}),\qquad
 Z\. =\. Z_0+z^{r+b}D,\qquad b\. =\. d+3 .
\end{equation}
The point is to count each member of $\mathcal X_h\setminus\mathcal C_1$ of length at least $r$
exactly once, regardless of the number of forbidden occurrences.

\smallskip
\subsection{Trimming the permutation}
Let $M=\delta_b$ and
$\mathcal U=\mathcal X_h\cup\{\gamma\oplus M:\gamma\in\mathcal X_h\}$.
The class $\mathcal X_h$ is closed under direct sums by the record rule.
It contains $\delta_{b-1}$ and avoids $M$.  Thus $\mathcal U$ is a
class and any occurrence of $M$ in it is the entire final summand,
since $M$ is sum indecomposable.  This also gives an effective finite
basis.  In the absence of $M$, a basis occurrence for $\mathcal X_h$
suffices to witness nonmembership.  In the presence of $M$, retain
this occurrence of $M$ and either one further point which is not to
its left and below it, or a basis occurrence for $\mathcal X_h$ among
the points to its left and below it.

Delete the $r$ largest entries, then the $r$ rightmost of those
remaining.  At either step delete everything if fewer than $r$
entries remain.  Call the resulting pattern the \defn{body}, and let
$\cY$ consist of permutations with body in $\cU$.
A point surviving either deletion in a subpattern also survives
that deletion in the original permutation.  Applying this observation
twice proves that $\cY$ is a class.  A forbidden occurrence in the body, together
with the $2r$ deleted entries, certifies nonmembership.
This gives an effective finite basis.

\smallskip
\begin{lem}\label{trimcut}
Every decreasing subsequence in $\mathcal Y$ has length at most $b+2r$.
For $|v|>2r$ we have
\[
 u\oplus v\.\in\.\mathcal Y
 \quad\Longleftrightarrow\quad
 u\.\in\.\mathcal X_h\ \ \text{and}\ \ v\.\in\.\mathcal Y .
\]
\end{lem}

\begin{proof}
At most $2r$ entries lie outside the body, which avoids $\delta_{b+1}$.
In $u\oplus v$ all deletions occur in $v$ and leave a nonempty body
there.  Thus any final summand $M$ of the resulting body lies entirely
in the part coming from $v$.  The claim follows by sum closure.
\end{proof}

Write $L_j(x)=\prod_{i=1}^j(x+i)$.  Reversing the two deletions
gives
\begin{equation}\label{trimcount}
 Y\. =\. \sum_{n<2r}n!\,z^n+
 z^{2r}L_{2r}(\theta)\bigl((1+z^b)F_h\bigr).
\end{equation}
Indeed, starting with a body of length $m$, first append $r$ entries
with arbitrary ranks, then insert the $r$ largest entries in arbitrary
positions.  At each step there is one more choice than the current
length.  Thus there are $(m+2r)!/m!=L_{2r}(m)$ choices.

\smallskip
\subsection{Marking an occurrence}
Call a member of $\mathcal Y$ \defn{active} if it contains
\[
 T\ominus M\ominus R,\qquad T,R\in S_r .
\]
Both $M$ and $R$ survive the first deletion since $T$ lies above
them.  All of $M$ survives the second deletion since $R$ follows it.
Thus the body is $\gamma\oplus M$ for $\gamma\in\cX_h$.
No point of $T$ or $R$ can be in the body, since it would extend
$M$ to a longer decreasing subsequence.  Thus $T$ and $R$ account for all $2r$ deleted points.
Since $T$ lies above $R$, the first deletion removes $T$ and
the second removes $R$.  Since $T$ precedes $R$, the latter occupies the last
$r$ positions in the original permutation.  The occurrence is unique.

Remove $M$, keep $\gamma$ and replace $T,R$ by $r$ marked points.
For $1\le i\le r$ take the position of the $i$-th smallest point
of $T$ and the value of the $i$-th smallest point of $R$.
Taking ranks in both coordinates gives a permutation $\sigma$
in which the marked points have pattern $T$.  These operations give a bijection with triples
$(\sigma,I,R)$, where $I$ is a set of $r$ positions whose deletion
leaves $\gamma\in\mathcal X_h$.  Indeed, move the marked points to
the top in their relative order, place their former values at the right
in order $R$, and insert $M$ after all of $\gamma,T$ and before $R$,
above all of $\gamma,R$ and below $T$.  It follows that the active permutations contribute
\[
 z^{2r+b}L_r(\theta)^2 F_h .
\]
For $|\gamma|=m$ the multiplicity is $\binom{m+r}r^2(r!)^2$, by
choosing the marked positions, their values, their order and $R$.

\smallskip
\subsection{The first bad tuple}\label{firsttuple}
Fix distinct $R_0,R_1\in S_r$.  Keep every inactive permutation.
Of the active permutations keep precisely the following two types.
\begin{itemize}
\item $R=R_0$, $\sigma\in\mathcal C_0$ and $I$ consists of the first
$r$ positions.
\item $R=R_1$, $\sigma\in\mathcal X_h$ and $I$ is the lexicographically
first increasing $r$-tuple of positions inducing a pattern outside
$\mathcal C_1$.
\end{itemize}
For $|\sigma|\ge r$ such a tuple exists exactly when
$\sigma\notin\mathcal C_1$, since any basis occurrence extends to
$r$ positions.  No change to either class at smaller lengths is needed.

These rules define a finitely based class $\mathcal Z$.  Indeed, keep
the entire occurrence $T\ominus M\ominus R$ in each test.  Deleting
other points simply deletes the corresponding unmarked entries of
$\sigma$, preserving all comparisons of retained positions and values.
The order $R$ and the marked pattern $T$ are already known.
In the second type, $T\in\cC_1$ certifies that the marked tuple
fails the test.  A failure of the first-position requirement needs one unmarked point before
the last mark.  Failure of membership in $\mathcal C_0$ or $\mathcal X_h$
needs at most a basis occurrence.  An earlier bad tuple needs at most
$r$ further points, and the lexicographic comparison is unchanged
when all other unmarked points are deleted.  Conversely, any such
failure persists in every extension in $\mathcal Y$ by uniqueness of
the displayed occurrence.  Thus we can enumerate a finite forbidden
set by the indicated bounds.

Writing $[z^{<r}]H$ for the terms of $H$ of degree less than $r$,
the two types contribute the terms of $C_0+F_h-C_1$ of degree at
least $r$, shifted by $r+b$.  Indeed each eligible $\sigma$ has one
choice of $I$ in the specified type and its unmarked part belongs
to $\cX_h$ by heredity.  This proves~\eqref{trimdiff} with
\begin{equation}\label{trimzero}
 Z_0\. =\. Y-z^{2r+b}L_r(\theta)^2 F_h+
 z^{r+b}\bigl(F_h-[z^{<r}](F_h+D)\bigr).
\end{equation}
Indeed the quadratic field in~\eqref{trimdiff} is closed under
differentiation, and the finite correction is computable.

\smallskip
\subsection{Proof of Theorem~\ref{mod}}
Fix $m\ge2$.  Use~\eqref{master} with $u=0$, $v=1$ and take
the two classes \ts $\cC_0,\cC_1\subseteq\cX(3g)$ \ts there.
Take $d=3g$, \ts $h=d+1$, and $r=\max(6g,m)$.  Both $L_{2r}(j)$ and $L_r(j)^2$ are divisible by $r!$ for
every $j\ge0$.  Subtracting the active count from~\eqref{trimcount}
shows that the inactive count is divisible by $m$ at every length
$n\ge2r$.

Keep all inactive permutations.  In the active part choose $m$
distinct orders for $R$.  For one order use the first type of
$\S$\ref{firsttuple}, requiring $\sigma\in\cC_0$ and marking
the first $r$ positions.  For the remaining $m-1$ orders do the
same with $\cC_1$ in place of $\cC_0$.  Allow no other active
permutations.  The same bounded witnesses give a finite basis.
If $e_n$ counts this new class, the bijection gives
\begin{equation}\label{modshift}
 e_n\. \equiv\. D_{n-r-b}\pmod m
 \qquad(n\ge 2r+b).
\end{equation}
Indeed the marked part contributes the indicated coefficient of
$C_0+(m-1)C_1$.  Extend the forbidden patterns to a common length
$k\ge2r+b$ at least as large as every forbidden length,
as in~$\S$\ref{common}.  The new counts are $n!$ for
$n<k$, hence divisible by $m$ for $\nu(m)\le n<k$.

For divisibility at every $n\ge\nu(m)$, use a machine which starts
signaling forever if a given computation halts and never signals
otherwise.  In this way passing to the tail in~\eqref{modshift}
cannot erase the distinction.  This proves $\PiI$-hardness.
For the other problems use the finiteness construction with
spacing~\eqref{lac}.  Finitely many signals give an eventually
zero sequence modulo $m$.  Infinitely many give infinitely many
isolated ones separated by unbounded runs of zeros, precluding
ultimate periodicity.  For $m=p$ prime, the latter series modulo
$p$ is transcendental by Lemma~\ref{gaps}, since a shift and a
finite initial change preserve transcendence.

The upper bounds follow by testing all indices, or guessing a
cutoff, a cutoff and period, or a polynomial equation over
$\FF_p(z)$ and checking all subsequent comparisons or all
coefficients as appropriate.  This proves the theorem and
Corollary~\ref{corpar}.\hfill$\square$

\section{Counting direct sums}\label{prefix}

Write $G\equiv H$ when $G-H\in\Q(z)$.  This relation is preserved
by addition and by multiplication by a rational function.

For a finite alphabet $\cR$ of indecomposable permutations, write
\[
 R(z)\. =\. \sum_{\rho\in\cR}z^{|\rho|},\qquad
 \cB\. =\. \Seq(\cR)
\]
for its inventory and the set of all direct sums of its letters,
including the empty sum.  We always require $\cR$ to contain all
the indecomposable patterns of its members.  Thus $\cB$ is a class,
and its series is $1/(1-R)$ by unique decomposition.

\smallskip
\begin{lem}\label{basis}
The class $\cB$ has an effective finite basis.  If $\cP,\cD$ have
effective finite bases, contain the empty permutation, and every
component in $\cP$ has length at most a given $l$, then
$\cP\oplus\cD$ has an effective finite basis.  Finite unions of classes with effective
finite bases also have effective finite bases.
\end{lem}

\begin{proof}
Join two entries by an edge if they form an inversion.  The resulting
graph of a nonempty permutation is connected exactly when the
permutation is indecomposable.  Indeed the vertices between
the endpoints of an edge are adjacent to at least one endpoint, so
connected components occupy intervals of positions, with no inversions
between them.  In a connected graph we can grow a connected induced
subgraph from any vertex to any prescribed size up to the order of
the graph.  Thus, for $\cB$, it suffices to forbid the indecomposables
outside $\cR$ through one more than the maximum letter length,
taken to be zero for an empty alphabet.

If a permutation fails to lie in $\cP\oplus\cD$, take its longest
initial string of whole components in $\cP$.  The suffix fails
$\cD$, so retain a forbidden occurrence there.  Let $\beta$ be
the first component of the suffix.  If $|\beta|\le l$, retain all of
$\beta$ and a forbidden occurrence for $\cP$ in the prefix through
$\beta$.  A cut for the retained permutation cannot split $\beta$,
and a cut after it already fails $\cP$.  If $|\beta|>l$, retain a
connected set of $l+1$ vertices in $\beta$ containing its first
entry.  A cut cannot split this set or include it in the prefix.
In either case a permissible prefix leaves the entire forbidden
occurrence for $\cD$ in the suffix.  This bounds the witness size
effectively.  For a union retain a forbidden occurrence for each
class.  In all cases one can list the nonmembers through the bound.
\end{proof}

\smallskip
\begin{lem}\label{cuts}
Let $R_h$ be the inventory of $\cR\cap\cX_h$.  Then
\[
  (\cB\oplus\cY)(z)\. \equiv\. \frac{1-R_h}{1-R}\,Y .
\]
If $\cH$ is any class closed under direct sums with series $H$,
and $R_{\cH}$ is the inventory of $\cR\cap\cH$, then
\[
  (\cB\oplus\cH)(z)\. =\. \frac{1-R_{\cH}}{1-R}\,H .
\]
\end{lem}

\begin{proof}
Take the longest initial string of components in $\cR$.
In a member of $\cB\oplus\cY$ the remaining suffix belongs to $\cY$
by heredity.  Conversely, any prefix in $\cB$ and suffix in $\cY$
give this unique decomposition provided the suffix is empty or its
first component is outside $\cR$.  Thus the series is
\[
 \frac1{1-R}\left(Y-\sum_{\rho\in\cR}z^{|\rho|}
                         \sum_{v:\,\rho\oplus v\in\cY}z^{|v|}\right).
\]
By Lemma~\ref{trimcut} the double sum agrees with $R_hY$ up to a
polynomial computable by enumerating $\rho\in\cR$ and $|v|\le2r$.
For a sum-closed class $\cH$ we have
$\rho\oplus v\in\cH$ exactly when both $\rho,v\in\cH$, so the
formula is exact at every length.
\end{proof}

\section{Cancellation in the quadratic field}\label{cancel}

We have to cancel the irrational parts of $Y$ and $Z_0$.
There are two difficulties.  After applying $\lambda$ we obtain
rational functions with a common denominator, and the coefficients
in the cancellation can have either sign.  We deal with signs first.
Lemma~\ref{cone} represents both signs of a high power of $z$ by
\emph{nonnegative} integer combinations of shifts of four functions.
A shift means multiplication by $z^j$ for some $j\ge0$.
Lemma~\ref{clear} clears the denominator.  In Section~\ref{finish}
we realize each summand by a separate family of permutations.

\smallskip
\subsection{A finite alphabet}
Write $\cH_0=\cX$, $\cH_*=\cX_*$, with series $H_0=F$, $H_*=F_*$.
Recall that $\lambda(F)=1$ and $\lambda(F_*)=q=-cz^2/(1-az)$.
Fix a large integer $m$ and take $\cJ$ to consist of all
indecomposables of lengths at most $m$.  Write $J$ for its inventory,
$J_i$ for that of $\cJ\cap\cH_i$, and
\[
 f\. =\. 1-J,\qquad g_i\. =\. 1-J_i\quad(i=0,*) ,\qquad
 j_m\. =\. [z^m]J .
\]
Here $j_m\ge(m-1)!$ by considering permutations starting with the
maximum.  On the other hand, for $B=(d+2)^2$ every $\cX_h$ has at
most $B^n$ elements of length $n$.  Color each point by the maximum
length of a decreasing subsequence ending there.  The colors are
at most $d+2$ and each color is increasing.  The colors in position
order and in value order determine the permutation.  In particular
$[z^n]J_i\le B^n$.

\smallskip
\begin{lem}\label{cone}
For all sufficiently large $m$, let $L=\lfloor m!/2\rfloor$.
There are at least $L$ indecomposables of length $m+1$ outside
$\cH_*$.  Each of $\pm z^{m+3}$ can be written effectively as a
sum of shifts, with repetitions, of the four functions
\begin{equation}\label{gen}
 g_0,\qquad g_0+z^{m+1},\qquad q f,\qquad q(g_*+Lz^{m+1}) .
\end{equation}
\end{lem}

\begin{proof}
The first assertion follows from $m!-B^{m+1}\ge L$.
Multiply~\eqref{gen} by $1-az$ to obtain polynomials $p_1,\ldots,p_4$.
Write
\[
 P\. =\. p_1+p_2+p_3\. =\. (1-az)(2g_0+z^{m+1})-cz^2f,\qquad
 p_4\. =\. -z^2 Q,\qquad Q\. =\. c(g_*+Lz^{m+1}) .
\]
We first find a multiple of each of $P,Q$ with positive coefficients.
Both have positive integer constant terms.  Their leading coefficients
are $cj_m-a$ and $cL$, respectively.  Every interior coefficient
of degree $i$ is at least $-(B')^i$ for a fixed integer $B'\ge1$,
since $[z^i]J_0,[z^i]J_*\le B^i$ and $cz^2J$ has nonnegative
coefficients.

Take $t=3B'$.  For either polynomial of degree $s$ the leading
coefficient is at least $t^s$ for large $m$, by factorial growth.
Multiply it by $M_s=1+tz+\cdots+(tz)^{s-1}$.  In every degree
$0\le n<2s$ the constant or leading term contributes at least
$t^n$, and all negative contributions together have magnitude at most
\[
 t^n\sum_{i\ge1}(B'/t)^i\. =\. t^n/2 .
\]
Thus $A=M_{m+2}P$ and $E=M_{m+1}Q$ have positive coefficients
throughout.

To obtain both signs, expand
\[
 z^2 E\,M_{m+2}(p_1+p_2+p_3)+A\,M_{m+1}p_4\. =\.0 .
\]
This writes zero as a sum of shifts of the $p_i$ containing both
$z^2p_1$ and $z^2p_2$, since $E(0)=c$.  Replacing one by the other in either
direction gives $\pm z^{m+3}(1-az)$.  Divide by $1-az$.
\end{proof}

\smallskip
\subsection{Clearing the common denominator}
By Lemma~\ref{est} with $s=2r$ and formulas
\eqref{trimcount}, \eqref{trimzero}, we have
\begin{equation}\label{norm}
 y\. :=\. \lambda(Y)\. =\. A_h/P_h,\qquad
 w\. :=\. \lambda(Z_0)\. =\. B_h/P_h ,
\end{equation}
where the integral polynomials $A_h,B_h$ are divisible by
$z^{h-d+1}$, have degrees $O(h)$ and sums of absolute coefficients
$\exp(O(h))$.  Indeed multiplication inside a derivative by $z^b$
just replaces $\theta$ by $\theta+b$ after moving $z^b$ outside.
Here $d,r$ are fixed, while $h$ will tend to infinity.  In particular
$P_h$ does not depend on $m$.

\smallskip
\begin{lem}\label{clear}
For all sufficiently large fixed $m$ and then all sufficiently
large $h$, let $N=\lfloor h/2\rfloor$.  There are polynomials
$T_+,T_-\in\N[z]$ supported in degrees at least $N$, of degrees $O(h)$
and sums of coefficients $\exp(O(h))$, for which
\[
 K\. :=\. f+T_++fT_-\.
 =\. (f+z^N)P_h\,[z^{<h}](1/P_h).
\]
\end{lem}

\begin{proof}
Let $Q_h=P_h[z^{<h}](1/P_h)-1$.  This polynomial is divisible
by $z^h$, and its sum of absolute coefficients is at most $C^h$
by Lemma~\ref{est}, for some $C$ independent of $m$.
With $K$ given by the right hand side of the lemma, we have
\[
 K-f\. =\. z^N+(f+z^N)Q_h .
\]
We will use the single term $z^N$ to cancel all negative terms
on the right.

Choose $m$ so large that $j_m^{1/(2m)}>C$ and write
$h-N=um+s$, with $0\le s<m$.  Since $f=1-J$,
\[
 z^N\. =\. fz^N\sum_{i=0}^{u+s-1}J^i+z^N J^{u+s}.
\]
The last term contains at least $j_m^u$ copies of $z^h$, obtained
by choosing $u$ letters of length $m$ followed by $s$ singletons.
For fixed $m$ and large $h$ this exceeds the sum of absolute
coefficients of $(f+z^N)Q_h$, which is $O_m(C^h)$.
Pair each negative monomial $-z^k$ there with one such copy.
Since $k\ge h$,
\[
 z^h-z^k\. =\. (f+J-z)\sum_{i=h}^{k-1}z^i .
\]
As $J-z$ has nonnegative coefficients, the result has the required
form $T_++fT_-$.  Here $T_-$ collects the multipliers of $f$ and
$T_+$ the remaining monomials.  All shifts are at least $N$.  The degrees are
$O(h)$ and the coefficient sums are $\exp(O(h))$ since $J$ is fixed
and only $O(h)$ powers are used.
\end{proof}

\section{Constructing one class}\label{finish}

\subsection{Distinguishing the summands}
We prove Theorem~\ref{convert}.  Direct sums will supply the rational factors
multiplying $Y$ and $Z$.  Then
we add the families from Lemma~\ref{cone} to cancel the remaining
irrational part.  Distinct components will record which summand
was chosen.

Fix $m,L$ as in
Lemmas~\ref{cone} and~\ref{clear}, and choose $L$ distinct
indecomposables $\sigma_1,\ldots,\sigma_L$ of length $m+1$ outside
$\cH_*$.  Every proper pattern of any $\sigma_j$ lies in
$\cA=\Seq(\cJ)$.  Choose $h$ large and $N=\lfloor h/2\rfloor$ as
above.

We need many distinct indecomposables, called \defn{markers}.
Take all $\tau\in S_{N-1}$ beginning with $1$ followed by the
next $b+2r+1$ values in decreasing order.  Divide them as evenly
as possible among the lengths $N\le n\le h^2$.  For each $\tau$
assigned to $n$, reserve the marker
\[
 \tau\ominus\delta_{n-N+1}.
\]
There are $(N-b-2r-3)!$ choices of $\tau$, so the supply at
\emph{each} length grows faster than any fixed exponential in $h$.
These markers are indecomposable and lie outside $\cY$ by
Lemma~\ref{trimcut}.
They form an antichain.  Indeed $\tau$ cannot be split as a nontrivial
skew sum, since it starts with its minimum.  An occurrence of $\tau$
in another marker cannot cross the skew cut or lie in the decreasing
tail.  It would therefore have to be the entire first part.

Let $\cR$ consist of $\cJ$, the $\sigma_j$, and all indecomposable
proper patterns of all reserved markers.  This alphabet is closed
under indecomposable patterns and contains no marker.  Write $\cB=\Seq(\cR)$, with series
$1/(1-R)$.  Recall that $R_h$ counts letters of $\cR$ in $\cX_h$.  Even with the entire reserve included, we have
\begin{equation}\label{reserve}
 \deg R_h\le N-1+d+2,\qquad
 \sum_n [z^n]R_h\le \exp(O(h)).
\end{equation}
Indeed an occurrence from $\cX_h$ uses at most $d+2$ entries in any
decreasing tail, and the exponential estimate follows by coloring
as in Section~\ref{cancel}.  We have taken $N>m+1$.

\smallskip
\subsection{The first families}
For clarity, we initially use each marker as an exact permutation.
We verify closure under taking patterns below.  Use one marker
$\omega$ of length $N$ and form
\[
 \cL_0\. =\. (\cB\oplus\cY)\ \cup\
               (\cB\oplus\omega\oplus\cZ).
\]
In addition to $\cL_0$, include the following families using a fresh
marker $\mu$ of length $n$ for each copy.
\[
\begin{array}{c|c}
 \text{family} & \text{number of copies at length }n\\ \hline
 \cA\oplus\mu\oplus\cL_0 & [z^n]T_+\\
 \mu\oplus\cL_0 & [z^n]T_-
\end{array}
\]
A marker in these expressions is a whole component.  Neither
$\cB$ nor $\cY$ contains a marker, and $\cZ\subseteq\cY$.
Thus the markers and their order identify the family, and all
cuts adjacent to them are unique.  By Lemma~\ref{cuts}, the series
of the union so far, multiplied by $f(1-R)$, is congruent to
\begin{equation}\label{base}
 K\bigl((1-R_h)Y+z^N Z\bigr).
\end{equation}
Indeed $\cL_0$ contributes $\bigl((1-R_h)Y+z^N Z\bigr)/(1-R)$
modulo rational functions, and the additional choices multiply this
by $1+T_+/f+T_-$.

\smallskip
\subsection{The remaining families}
Each additional choice uses a fresh marker $\eta$ of some length $n$
and an index $i=0,*$.  The table gives the exact contribution after
multiplying the series by $f(1-R)$.  Use $i=*$ in the first row.
In the second row take $(i,u)=(0,0),(0,1)$ or $(*,L)$.
\[
\begin{array}{c|c}
 \text{family} & \text{contribution}\\ \hline
 \cB\oplus\eta\oplus\cH_i & z^n f H_i\\[3pt]
 \displaystyle
 \cB\oplus\eta\oplus
 \left((\cA\oplus\cH_i)\ \cup\
  \bigcup_{j=1}^{u}(\cA\oplus\sigma_j\oplus\cH_i)\right)
 & z^n(g_i+u z^{m+1})H_i
\end{array}
\]
Here $\cH_i\subseteq\cX_h\subseteq\cY$ and
$\cH_0\subseteq\cH_*$.  In the second row the indicated
$\sigma_j$ is a unique component outside $\cA$ and $\cH_i$
after $\eta$, so the union is disjoint.  The contribution without
a $\sigma_j$ uses Lemma~\ref{cuts} with $\cA$ in place of $\cB$.
Applying $\lambda$ to the last column gives exactly the four
functions in~\eqref{gen} multiplied by $z^n$.

\smallskip
\subsection{Closure and finite bases}
For any choices of these additional families, the union with the
first families is a finitely based class.  To see this, replace
every exact marker and every displayed $\sigma_j$ by the finite
class of all its patterns, including itself.  We show that the
union is unchanged.
\begin{itemize}
\item A proper pattern of $\omega$ belongs to $\cB$ and is absorbed
into the prefix of $\cB\oplus\cY$, since $\cZ\subseteq\cY$.
A proper pattern of a front marker $\mu$ also belongs to $\cB$.
Since $\cA\subseteq\cB$ and $\cB\oplus\cL_0=\cL_0$, this leaves
a member of $\cL_0$.
\item With $\eta$ retained, a proper pattern of $\sigma_j$ is absorbed
into $\cA$, leaving the term without $\sigma_j$.  A proper pattern of
$\eta$ lies in $\cB$.  All intervening components up to $\cH_i$
then belong to $\cB$, including any retained $\sigma_j$.  The result
lies in $\cB\oplus\cY$.
\end{itemize}
After replacement each expression is a finite union of direct sums
of classes, with bounded component sizes in every factor except
possibly the last.  Finite classes have effective finite bases by
checking through one more than their maximum length.  Applying
Lemma~\ref{basis} from right to left proves the assertion.

\smallskip
\subsection{Choosing the multiplicities}
In~\eqref{base}, separate off $z^{r+b}D$ from $Z$ as in
\eqref{trimdiff}.  The negative of the normalized irrational part
of the remaining expression is
\begin{equation}\label{target}
 W\. =\. -K\bigl((1-R_h)y+z^N w\bigr).
\end{equation}
This is an \emph{integer polynomial}, since $K/P_h$ is an integer
polynomial by Lemma~\ref{clear}.  By~\eqref{norm} and~\eqref{reserve},
$W$ has degree $O(h)$, sum of absolute coefficients $\exp(O(h))$, and is divisible
by $z^{h-d+1}$.

For each term of $W$ use the corresponding number of copies of the
representation of $z^{m+3}$ or $-z^{m+3}$ in Lemma~\ref{cone},
shifted to that degree.  All shifts of the generators obtained this
way are at least $h-d+1-(m+3)\ge N$ for large $h$.  The representations
are fixed independently of $h$, so the largest shift is $O(h)$
and the number of copies is $\exp(O(h))$.  The same bounds hold for
the front markers by Lemma~\ref{clear}.  The supply at every reserved length is therefore sufficient.
The degree bound in~\eqref{reserve} is why the reserve could
be chosen \emph{before} computing $W$.

Use the last table to realize each shift, and call the resulting
union $\cV$.  By construction, the part of $f(1-R)V$ left after
subtracting $Kz^{N+r+b}D$ is in $\Q(z,\sqrt{\Delta})$ and has
$\lambda$ equal to zero.  It is therefore rational.  This proves
\eqref{bridge}, with
\begin{equation}\label{factor}
 U_2\. =\. \frac{Kz^{N+r+b}}{f(1-R)}\ne0 ,
\end{equation}
since $K(0)=f(0)=1$ and $R(0)=0$.  To compute $U_1$, retain
the rational correction in Lemma~\ref{cuts}, use $Z_0$ in place of
$Z$ and add the contributions in the tables.  All operations take
place in the explicit quadratic field.

To find suitable parameters, try pairs $(m,h)$ in increasing order
of $m+h$.  All tests are finite.  Check the two identities from
Lemma~\ref{cone}, nonnegativity of $T_\pm$ in Lemma~\ref{clear},
the polynomial~\eqref{target} and the supply of distinct markers
at each required length.  Discard a pair if a size condition or
any check fails.  The bounds above guarantee success.
Lemma~\ref{basis} then gives a finite forbidden list.  This completes the proof of
Theorem~\ref{convert}.\hfill$\square$

\smallskip
\subsection{Completion of the proof of Theorem~\ref{main}}\label{completion}
Use~\eqref{master} with $u=0$, $v=1$ and~\eqref{lac}.  Before
the common-length extension we have two classes in $\cX(3g)$
with difference $D=\sum_t z^{N_t}$, summed over signal times.
Theorem~\ref{convert} gives a single class with generating function
$U_1+U_2 D$.  In the finite case this is rational.  In the infinite
case it is differentially transcendental by Lemma~\ref{gaps}.

Take $k$ at least the largest forbidden length and larger than
$\max(h^2,b+2r)$.  Every decreasing subsequence of a member of
$\cV$ is confined to one component, hence has length at most this
maximum by construction and Lemma~\ref{trimcut}.  Consequently the
extension to length $k$ includes $\delta_k$ and changes the series
by a polynomial.  This proves all four lower bounds.  The upper
bounds were proved in~$\S$\ref{upper}.  Theorem~\ref{main} and
Corollary~\ref{corgf} follow.\hfill$\square$

\smallskip
\subsection{Proof of Theorem~\ref{promise}}
For the upper bound clear denominators and test one coefficient
at a time.  For hardness use a machine signaling at most once
in the preceding construction and take $r=6g$.  By~\eqref{master},
$D$ is zero or a single monomial of degree greater than $r$.
Thus $V=U_1+U_2D$ is rational in either case.

Make a second class with the very same choices, replacing $\cC_1$
by $\cC_0$ in the second type of~$\S$\ref{firsttuple}.  Since
$[z^{<r}]D=0$, the correction in~\eqref{trimzero} is unchanged.
The second series is therefore exactly $U_1$.  By~\eqref{factor},
\[
 U_2\. =\. \frac{z^{N+r+b}}{1-R}
               \left(1+\frac{T_+}{f}+T_-\right).
\]
Every coefficient from degree $N+r+b$ on is positive, since $\cR$
contains the singleton and all coefficients in parentheses are
nonnegative.  Thus the two counts agree everywhere if there is no
signal, and the first is eventually strictly larger otherwise.

Extend both bases to the same length $k$.  This preserves the two
alternatives.  The second series after extension is a computable
rational function $H$, obtained from $U_1$ by changing finitely
many coefficients.  This gives both reductions.  An algorithm
recovering rational expressions under the promise would decide their
equality by cross multiplication, proving Corollary~\ref{corpromise}.\hfill$\square$

{\small
\filbreak
\section{Final remarks}\label{remarks}

\subsection{}\label{poly}
Is $G_{\cF}$ a polynomial?  Is $a_n=a_n(\cF)$ eventually a
polynomial in $n$?  Is $G_{\cF}$ rational?  The first two questions
have simple tests.

We have $a_n=0$ for some $n$ if and only if $\cF$ contains both
an increasing and a decreasing permutation.  Otherwise a monotone
permutation survives at every length.  For forbidden monotone lengths $s,t$,
we have $a_n=0$ for $n>(s-1)(t-1)$ by Erd\H os and Szekeres~\cite{ES}.

The \defng{Fibonacci dichotomy} of Kaiser and Klazar~\cite{KK} says that either $a_n$ is eventually polynomial
or $a_n\ge F_n$ for all $n$, where $F_0=F_1=1$ and
$F_{n+2}=F_{n+1}+F_n$.  See also~\cite{HV06}.  Thus a polynomial
\emph{upper bound} already implies eventual polynomiality.

Here is the test of Albert, Atkinson and Brignall~\cite[Thm.~1]{AAB}.
For $\eps,\eps'\in\{+,-\}$ let $W_{\eps\eps'}$ consist of
concatenations of two monotone words with the indicated directions,
allowing empty words.  Their values can interleave arbitrarily.
Let $\cL_2=\Seq(\{1,21\})$, and let $\cL_2^R$ consist of the reversals
of its members.  Then $a_n$ is eventually polynomial if and only if
$\cF$ meets \emph{each} of the ten classes
\[
 W_{\eps\eps'},\qquad W_{\eps\eps'}^{-1},\qquad \cL_2,\qquad \cL_2^R .
\]
Here $W^{-1}=\{\pi^{-1}:\pi\in W\}$.  All tests take linear time.
For $W_{\eps\eps'}$, check if the longest prefix and suffix of the
prescribed directions cover the word.  The class $\cL_2$ has series
$1/(1-z-z^2)$, so rationality already occurs at the Fibonacci threshold.

\smallskip
\subsection{}
One can even recover the eventual polynomial from the basis.
By~\cite[Thm.~1.3]{HV}, members of a polynomial class split into
boundedly many monotone intervals of consecutive values.
Homberger and Vatter~\cite{HV} give an enumeration algorithm from
a description by peg permutations.  Here is a direct procedure.

Call a pair of adjacent entries a
\defn{break} if their values differ by more than one.  There are
boundedly many breaks.  A permutation with at least $t$ breaks
contains a pattern of length at most $3t$ with at least $t$ breaks.
For each of $t$ breaks retain the two entries and one entry strictly
between them in value.  All $t$ breaks survive.  Thus we simply
increase $t$ until no class member of length at most $3t$ has
$t$ or more breaks.

Cut at every break.  The resulting intervals are monotone, since
consecutive differences of absolute value one cannot change sign.
Record the relative order of the intervals, their directions and
their lengths truncated at $q$, where $q\ge2$ is at least the largest
forbidden length.  Give a singleton only one direction.  These finite
data determine all patterns of length at most $q$, since at most
$q$ entries are used in any interval.  They also determine whether
each cut is a break.  A cut fails to be a break precisely when the two value
ranges are adjacent and the facing entries are the neighboring
endpoints.  This depends only on the order, the directions and
which intervals are singletons.

We may therefore enumerate all valid data through the bound just
found.  In each case a recorded length $i<q$ contributes $z^i$ and
a recorded length $q$ contributes $z^q/(1-z)$.  Summing these products,
including the empty product, counts each permutation once.  Expansion
of the powers of $(1-z)^{-1}$ gives the polynomial and a cutoff.
Thus for two polynomially growing classes one can decide equality,
eventual equality and eventual order by comparing two polynomials
and finitely many initial terms.  If exactly one class has polynomial
growth, the other is eventually strictly larger by the Fibonacci dichotomy.

\smallskip
\subsection{}
What if only the \emph{difference} is polynomially bounded?
Even for $|D_n|\le1$, Wilf-equivalence is undecidable.  Under
\eqref{unit}, eventual polynomiality of $D_n$ is itself undecidable.
The individual counts in Theorem~\ref{main} can be made to exceed any prescribed
$c^n$ for all large $n$, in both the rational and the differentially
transcendental cases.  Indeed, $\cV$ contains $\cA$, with at least
$j_m^{\lfloor n/m\rfloor}$ members of length $n$.  Since $j_m\ge(m-1)!$, we can
choose $m$ with $j_m^{1/m}>c$.  The common-length extension affects
only finitely many terms.

\smallskip
\subsection{}\label{single}
We return to single patterns.  Garrabrant and Pak~\cite[Conj.~8.5]{GP}
conjecture that both Wilf-equivalence and equality modulo two are
decidable in this case.  Stankova and West~\cite[Conj.~2]{SW}
conjecture that two Wilf-inequivalent patterns of the same length
are eventually strictly ordered.  Infinitely many ties would suffice
to disprove the latter conjecture, even without a single reversal.
Our construction uses common forbidden patterns in an essential
way and leaves both questions open.
}

\bigskip
\textcolor{blue}{
\subsection*{AI disclaimer}
Except for this disclaimer,
this paper is fully written by ChatGPT-6 Pro in response to a long series
of well chosen prompt.  The author made no mathematical contribution to the paper,
made no effort to check the validity of the results, and takes
no credit for obtaining them.
}
\vskip.5cm

\filbreak

\vskip.5cm
\end{document}